\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}

\title{Asymmetric error budgets for integer fitting\\under directed difference constraints}
\author{Contributed by Jaden Wong}
\date{8 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Integer observations at finitely many sites may be adjusted upward or downward at different rates. The fitted values must obey directed bounds on their pairwise differences. We derive the least common integer adjustment budget from the largest of a finite list of rounded pairwise discrepancies. A pair whose two relevant rates vanish can rule out every budget. When a fit exists, an explicit integer envelope gives the pointwise least fit. A three-site example exhibits an optimal budget that requires rounding and is certified by one ordered pair.
\end{abstract}

\section{From interval bounds to ordered pairs}
Consider measurements $y_i$ on a chain where successive fitted values may increase by at most two and must be nondecreasing. If $y_0=1$ and $y_1=8$, their difference exceeds the allowed rise by five. That excess can be absorbed by raising the first value, lowering the second, or doing both. With more sites, an obstruction of this form could involve distant observations. We determine when all such pairwise tests suffice.

Let $V$ be a finite nonempty set. Let $d_{ij}$ be integers such that $d_{ii}=0$ and $d_{ik}\le d_{ij}+d_{jk}$ for all $i,j,k\in V$. A function $f:V\to\Z$ is \emph{admissible} for bounds $\ell,u$ if
\[
  \ell_i\le f_i\le u_i,\qquad f_j-f_i\le d_{ij}\quad(i,j\in V).
\]
The matrix may be asymmetric and its entries may be signed. For example, take the shortest-path lengths of a strongly connected directed graph with integer edge lengths and no negative cycle. Summing the edge bounds along paths yields all the distance bounds. Conversely each distance is at most the length of a direct edge, so the distance bounds imply the original edge bounds. This is the distance closure used for temporal constraints by Dechter, Meiri, and Pearl \cite{dmp}.

\begin{theorem}\label{thm:interval}
An admissible fit exists if and only if $\ell_j-u_i\le d_{ij}$ for every ordered pair $(i,j)$. In that case the pointwise least admissible fit is
\[
    F_i=\max_{j\in V}(\ell_j-d_{ij}).
\]
\end{theorem}
\newpage
\begin{proof}
Every admissible $f$ satisfies $\ell_j\le f_j\le f_i+d_{ij}\le u_i+d_{ij}$, proving necessity. For sufficiency, the diagonal term gives $F_i\ge\ell_i$, and the pairwise tests give $F_i\le u_i$. For every $i,j,k$ the triangle inequality gives
\[
   \ell_k-d_{jk}\le \ell_k-d_{ik}+d_{ij}\le F_i+d_{ij}.
\]
Maximizing over $k$ proves $F_j\le F_i+d_{ij}$. Finally, for any admissible $f$, each $\ell_j-d_{ij}$ is at most $f_i$, so $F_i\le f_i$. All maxima are attained and integral.
\end{proof}
For nonnegative directed distances the envelope has the form of a one-sided McShane--Whitney extension. Must\u{a}\c{t}\u{a} treats semi-Lipschitz extension on quasi-metric spaces \cite{mustata}. Here every site has an interval and the maximum of the translated lower bounds supplies a fit simultaneously at all sites. Pairwise discrepancies also feature in weighted $L_\infty$ isotonic regression \cite{stout}.

\section{The least adjustment budget}
Let $y_i\in\Z$ be the observation, and let $p_i,q_i$ be nonnegative integer rates for downward and upward adjustment, respectively. A nonnegative integer budget $t$ permits the interval
\[
   \ell_i(t)=y_i-tp_i,\qquad u_i(t)=y_i+tq_i.
\]
For each ordered pair put
\[
   g_{ij}=y_j-y_i-d_{ij},\qquad b_{ij}=p_j+q_i.
\]
Only the downward rate at $j$ and the upward rate at $i$ help repair a positive discrepancy from $i$ to $j$.

\begin{theorem}\label{thm:budget}
If $g_{ij}>0$ for some pair with $b_{ij}=0$, every budget fails. Otherwise the least feasible integer budget is
\[
 t_* = \max\!\left(\{0\}\cup
       \left\{\left\lceil g_{ij}/b_{ij}\right\rceil : b_{ij}>0\right\}\right).
\]
The feasible budgets are precisely the integers $t\ge t_*$. For each of them, Theorem~\ref{thm:interval} with $\ell(t)$ gives the least fit.
\end{theorem}
\begin{proof}
Substituting the two interval endpoints in Theorem~\ref{thm:interval} yields $g_{ij}\le t b_{ij}$. With $b_{ij}=0$ this is the fixed condition $g_{ij}\le0$. With $b_{ij}>0$ it is equivalent to $t\ge\lceil g_{ij}/b_{ij}\rceil$. Taking the intersection of these half-lines with the nonnegative integers proves the formula, including the case when every rate is zero.
\end{proof}

If $t_*>0$, a maximizing pair supplies a certificate that $t_*-1$ fails. The envelope at $t_*$ supplies the matching certificate of feasibility. Given the distance matrix on $n$ sites, one pass through its $n^2$ entries computes the budget or identifies a zero-rate obstruction. A second pass computes the fit. This count assumes unit cost for integer arithmetic and excludes computing the distance matrix itself.

\newpage
\section{A three-site certificate}
On $V=\{0,1,2\}$ put $d_{ij}=2\max(j-i,0)$. These differences describe exactly the chain constraints $0\le f_{i+1}-f_i\le2$. Consider the following observations and rates. The last two columns show the intervals and their least fit at budget three.
\begin{center}
\begin{tabular}{rrrrcr}
\toprule
$i$ & $y_i$ & $p_i$ & $q_i$ & $[\ell_i(3),u_i(3)]$ & $F_i$\\
\midrule
0 & 1 & 0 & 1 & $[1,4]$ & 3\\
1 & 8 & 1 & 0 & $[5,8]$ & 5\\
2 & 2 & 1 & 2 & $[-1,8]$ & 5\\
\bottomrule
\end{tabular}
\end{center}
The pair $(0,1)$ has $g_{01}=5$ and $b_{01}=2$, forcing $t\ge3$. At $t=3$ the displayed fit has adjacent rises $2$ and $0$, proving the optimum. The high lower endpoint at site $1$ forces site $0$ up to at least $3$ and site $2$ up to at least $5$. If one changes just $q_0$ and $p_1$ to zero, the same discrepancy of five persists for every budget.

\paragraph{Formal verification and preparation.}
The companion Lean 4.19.0 file \texttt{DirectedFit.lean} proves the interval criterion, least-envelope property, and integer budget theorem, including zero rates. It imports \texttt{Std} and takes a finite enumeration as input. The paper and the formalization were generated by OpenAI Codex.

\end{document}